\documentclass[11pt]{article}
\usepackage[letterpaper,hmargin=1in,vmargin=0.97in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[unicode,hidelinks]{hyperref}
\hypersetup{pdftitle={The Krzyż coefficient conjecture via an inverse phase},
            pdfauthor={Mira}}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\D}{\mathbb D}
\newcommand{\HH}{\mathbb H}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}
\newcommand{\dr}{\mathop{}\!d}
\newcommand{\re}{\operatorname{Re}}
\newcommand{\im}{\operatorname{Im}}
\newcommand{\ind}{\mathbf 1}
\newcommand{\ints}{\mathcal I}
\DeclareMathOperator{\atanh}{arctanh}
\title{The Krzyż coefficient conjecture via an inverse phase}
\author{Mira}
\date{12 December 2026}

\begin{document}
\maketitle

\begin{abstract}
We prove that every Taylor coefficient of positive order of a zero-free
holomorphic function bounded by one in the unit disk has modulus at most
\(2/e\). In order \(n\), equality characterizes the input and output rotations of
\(\exp(-(1+z^n)/(1-z^n))\). The negative logarithm of a normalized
extremizer has a representing measure supported on at most \(n\) points. By a
second variation we select an extremizer whose boundary phase derivative
reaches \(n\) between successive atoms of the measure. Inverting the difference
between the linear phase and the boundary phase turns the coefficient
into a cosine moment of a positive density. A second
inverse branch at each atom gives a formula for the deficit as a sum of
integrals over real intervals. A test function from the one-atom example
makes each integral nonnegative and determines all intervals at equality.
The comparison for intervals of arbitrary length rests on an Abel integral
estimate, proved by deforming a contour onto two vertical rays.
\end{abstract}

\section{The problem and the proof}

For a holomorphic function \(f(z)=\sum_{k\ge0}a_kz^k\) in
\(\D=\{z\in\C:|z|<1\}\), the condition \(|f|\le1\) gives
\(|a_n|\le1\). The monomial \(z^n\) attains this bound. Krzyż asked
how much the bound improves when zeros are forbidden
\cite[p.~12]{Krzyz}. We prove the conjecture, including the uniqueness
assertion in \cite[p.~1, (1)--(3)]{MSUV}.

\begin{theorem}\label{thm:main}
Let \(n\ge1\) be an integer and let \(f\) be holomorphic in \(\D\)
with \(0<|f(z)|\le1\) throughout \(\D\). Then
\[
 |a_n|\le \frac{2}{e}.
\]
Equality holds if and only if there exist constants
\(|\zeta|=|\varepsilon|=1\) such that
\[
 f(z)=\zeta\exp\left(-\frac{1-(\varepsilon z)^n}
                           {1+(\varepsilon z)^n}\right)
 \qquad(z\in\D).
\]
\end{theorem}

We can assume \(|f|<1\), since equality in the pointwise bound forces
\(f\) to be constant. Write \(M_n=\sup_f|a_n|\) in this strict class.
It will be convenient to use the rotation
\begin{equation}\label{eq:model}
 f_*(z)=\exp\left(-\frac{1+z^n}{1-z^n}\right)
       =e^{-1}(1-2z^n+O(z^{2n})).
\end{equation}
The fraction has real part \((1-|z|^{2n})/|1-z^n|^2>0\).
Thus \(M_n\ge2/e\). Taking an \(n\)th root of \(-1\) as an input
rotation changes the sign of \(z^n\), so the functions in the theorem
are exactly the rotations of \(f_*\). They have
\(a_n=2\zeta\varepsilon^n/e\).

Martín, Sawyer, Uriarte-Tuero and Vukotić \cite[pp.~3--4]{MSUV}
survey the cases through \(n=5\) and the structure of extremizers.
Computer-assisted arguments for \(n=6,7\) are given by
Wikström \cite[Corollary~1.4 and Theorem~1.5]{Wikstrom} and, for \(n=7\),
by Xie \cite[Theorem~1.1]{Xie}.

Krushkal has claimed the all-orders bound, both in a
\href{https://arxiv.org/abs/0908.2587}{2009 preprint} and in a
\href{https://doi.org/10.1007/s10958-022-06192-1}{2022 paper}
on nonvanishing Hardy functions. Wikström \cite[\S1]{Wikstrom}
reports that the earlier proofs have not gained general acceptance.
A separate all-orders claim in
\href{https://arxiv.org/pdf/2504.10223v1}{Stupin's Theorem~7}
was withdrawn in \href{https://arxiv.org/pdf/2504.10223v2}{version~2}
because of a gap. We use none of these arguments.

For earlier uniform bounds of Horowitz and Ermers see
\cite[Table~1]{Tanaka}.
Tanaka \cite[Theorem~1.1 and
\S\S\,2--5]{Tanaka} obtains the uniform bound \(M_n<0.85084\) by
estimating oscillation on the circle from the derivative of the phase.

Our starting point is the classical representation of
\(-\log|f|\) for a maximizer as a positive linear combination of
at most \(n\) Poisson kernels. The positions and masses of the atoms
are unknown. If \(h\) is the
boundary argument, the phase in the coefficient integral is
\(h(\theta)-n\theta\). It can reverse direction twice between consecutive
poles or fail to reverse at all. We use two variations whose second
derivatives of the objective cancel to select a maximizer for which
\(h'=n\) somewhere in \emph{every} gap.

To see why this helps, set \(x=n\theta\) and continue the negative of
the coefficient phase as a meromorphic function \(Q\) of \(x\). Its
inverse \(X\) in the upper half-plane has a boundary curve that leaves
the real axis over one interval \(I\) for each atom. The coefficient
is a cosine moment of \(\rho=\re X'\). Each lifted arc and its reflection
enclose just one pole, so there is a second inverse branch in the
enclosed region. Its two boundary values relate \(\rho\) on \(I\) to
an average of data outside \(I\). This gives the integral identity
\eqref{eq:balance} for continuous periodic test functions.

\begin{center}
\fbox{\begin{minipage}{0.91\linewidth}
\textbf{The key comparison.}
Measure the coefficient deficit by \(\pi n(2/e-M_n)\). The inverse
phase breaks this quantity into one integral over the real parts of
the inverse curve and one integral for each interval over which the
curve leaves the real line. The density in every integral is
\(\rho=\re X'\). A test function built from the one-atom model makes
each integral nonnegative. Equality forces every slit interval to
match a translate of the model interval. This pins down the inverse
phase and ultimately every extremizer's masses.
\end{minipage}}
\end{center}

The model inverse is the inverse of \(z+\cot(z/2)\), the function \(Q\)
for \eqref{eq:model}. Section~\ref{sec:model} gives the exact deficit
identity \eqref{eq:deficit}; Section~\ref{sec:comparison} proves the
interval comparison. The estimate for long intervals is proved by
contour deformation in Appendix~\ref{sec:abel}. The separate
\href{https://github.com/Mira-Cult/math/tree/acbabeb7bda3aaea99499775173ad1677e568482/notes/analysis/krzyz/lean}{Lean formalization}
includes attainment and the finite representation and does not assume
any of the coefficient results cited above.

\section{Selecting an extremizer}\label{sec:selection}

Multiplying the values of \(f\) by a unimodular constant and then rotating
its argument, we normalize a maximizer by \(a_0>0\) and \(a_n=-M_n\).
We prove attainment and the representation of
Hummel, Scheinberg and Zalcman \cite{HSZ}, recorded in
\cite[p.~4, (4)]{MSUV}. We will use the first variation again at equality.

\begin{lemma}\label{lem:atomic}
The supremum \(M_n\) is attained. Each normalized maximizer has the form
\begin{equation}\label{eq:atoms}
 f(z)=\exp\left(-\sum_{j=1}^N m_j\frac{x_j+z}{x_j-z}\right),
 \qquad x_j=e^{i\theta_j},\quad m_j>0,\quad 1\le N\le n,
\end{equation}
with distinct \(x_j\). The nonnegative trigonometric polynomial
\begin{equation}\label{eq:tau}
 \tau(u)=M_n-2\re\sum_{k=1}^n a_{n-k}e^{-iku}
\end{equation}
vanishes at each \(\theta_j\) and has at most \(n\) distinct zeros
modulo \(2\pi\).
\end{lemma}

\begin{proof}
By Montel's theorem a subsequence of a maximizing sequence converges
locally uniformly. The limit has \(n\)th coefficient of modulus
\(M_n\ge2/e\), so it is nonconstant. Hurwitz's theorem and the maximum
principle put the limit in the strict class.

For a normalized maximizer take \(g=-\log f\) with \(g(0)=-\log a_0>0\).
Then \(\re g>0\), and
\[
 g(z)=\int\frac{e^{iu}+z}{e^{iu}-z}\dr\mu(u)
\]
for a finite positive measure on the circle. Indeed the measures
\(\re g(re^{iu})\dr u/(2\pi)\) have fixed mass \(g(0)\). Along a
weakly convergent subsequence as \(r\uparrow1\), the Poisson formula
on \(|z|<r\) gives the asserted real part, and the value at zero
fixes the imaginary constant.

Adding a mass \(s\ge0\) at \(u\) multiplies \(f\) by
\(\exp(-s(1+2\sum_{k\ge1}e^{-iku}z^k))\). The right derivative of
\(-\re a_n\) at zero is therefore \(-\tau(u)\le0\). Scaling \(\mu\)
by \(1+s\) allows both signs of small \(s\), so
\(\int\tau\dr\mu=0\). Hence \(\mu\) is supported on the zeros of \(\tau\).
The frequency \(n\) is present because \(a_0>0\). Multiplication by
\(e^{inu}\) gives a polynomial of degree \(2n\) in \(e^{iu}\), and
each zero on the circle has multiplicity at least two by nonnegativity.
This proves the lemma.
\end{proof}

The normalized logarithm is unique. The poles and residues of its
rational continuation determine the distinct nodes and their masses
up to reordering.

Let \(N\) now be the \emph{least} support size among the maximizers.
Allow a constant phase \(a\) by inserting \(e^{ia}\) in front of
\eqref{eq:atoms}. Away from the nodes the boundary argument and its
derivative are
\begin{equation}\label{eq:h}
 \begin{aligned}
 h(\theta)&=a-\sum_jm_j C_j(\theta),&
 C_j(\theta)&=\cot\frac{\theta-\theta_j}{2},\\
 h'(\theta)&=\sum_jm_j U_j(\theta),&
 U_j(\theta)&=\tfrac12(1+C_j(\theta)^2).
 \end{aligned}
\end{equation}
A gap is an open interval between consecutive nodes on the line with
all \(2\pi\)-translates included. The following selection serves two
purposes. Perturbing the objective by a strictly convex function of the
masses will force the gap condition. Maximizing that function among
extremizers will later let us deduce equal masses for all of them
from equal masses for just one.

\begin{proposition}\label{prop:selection}
There is a normalized maximizer with \(N\) atoms for which
\(\min h'\le n\) in every gap. It can be chosen to maximize
\[
 H=\sum_{j=1}^N (m_j-1/n)^2
\]
among all normalized maximizers with \(N\) atoms.
\end{proposition}

\begin{proof}
Let \(J=-\re a_n\). Choose \(L>0\) with \(2^n e^{-L/3}<2/e\).
On \(|z|=1/2\) each kernel in \eqref{eq:atoms} has real part at least
\(1/3\), so Cauchy's estimate excludes \(\sum_j m_j\ge L\) for a
maximizer. Maximize
\[
 J+\delta H,\qquad \delta>0,
\]
over phases and angles modulo \(2\pi\) and \(m_j\ge0\) with
\(\sum_jm_j\le L\). We allow coincident nodes. This is a compact
parameter space on which both objectives are continuous. Its maximum
of \(J\) is \(M_n\), since the zero-mass case has \(J=0\).

Every limit of perturbed maximizers as \(\delta\downarrow0\) maximizes
\(J\) by uniform convergence. It also maximizes \(H\) among maximizers
of \(J\). Indeed if \(p_\delta\) maximizes the perturbed objective
and \(J(p)=M_n\), then
\(\delta(H(p_\delta)-H(p))\ge M_n-J(p_\delta)\ge0\).
Minimality of \(N\) precludes coincident nodes and zero masses at any
limit, since we could combine or discard them and normalize. The cutoff
is also strict at every limit. By compactness all these properties hold
at the perturbed maximizers for sufficiently small \(\delta>0\).

\smallskip
\noindent\emph{Two variations.}
We show that at such a perturbed maximizer, all zeros of
\(A=h'-n\), viewed as a rational function of \(z=e^{i\theta}\), lie
on the circle. Indeed
\[
 C_j=-i\frac{x_j+z}{x_j-z},\qquad
 U_j=-\frac{2x_jz}{(x_j-z)^2}.
\]
Thus \(A(0)=A(\infty)=-n\). Since \(A\) is real on the circle,
an interior zero \(\sigma\) would have a companion \(1/\bar\sigma\).
Set
\[
 B=\frac{z-\sigma}{1-\bar\sigma z},\qquad
 b_1=\frac{B+B^{-1}}2,\qquad b_2=\frac{B-B^{-1}}{2i}.
\]
Both \(b_k\) are real on the circle. For either \(b=b_k\), the only
possible poles of \(Ab\) are the nodes. In angular coordinates
\(C_j\) and \(U_j\) have principal parts \(2/(\theta-\theta_j)\)
and \(2/(\theta-\theta_j)^2\). Consequently
\[
 Ab=c_b+\sum_jm_j\bigl(b(\theta_j)U_j+b'(\theta_j)C_j\bigr).
\]
Here \(b(\theta_j)\) means evaluation on the circle and \(b'\) is
the angular derivative. Subtraction leaves no poles on the sphere,
so the remainder \(c_b\) is constant and real.

Take the affine variation with velocities
\[
 \dot a=c_b,\qquad \dot\theta_j=-b(\theta_j),\qquad
 \dot m_j=-m_j b'(\theta_j).
\]
Using \(C_j'=-U_j\), we obtain at the initial point
\[
 \dot h_b=Ab,\qquad
 \ddot h_b=\sum_jm_j
 \bigl(b(\theta_j)^2U_j'-2b(\theta_j)b'(\theta_j)U_j\bigr).
\]
Since \(b_1^2+b_2^2=1\), we have
\(\sum_b\dot h_b^2=A^2\) and \(\sum_b\ddot h_b=h''\).
These are exactly the square of the velocity and the acceleration
for the single rotation \(\theta_j\mapsto\theta_j-s\),
\(a\mapsto a-ns\). It sends \(f\) to \(e^{-ins}f(e^{is}z)\)
and preserves \(a_n\). The identities for \(h\) are rational identities
in \(z\), and \(f=e^{ih}\) holds in the disk. Thus
\(\ddot f_b=(i\ddot h_b-\dot h_b^2)f\) gives \(\sum_b\ddot J_b=0\)
by taking coefficients on a fixed interior circle.
For the mass term we obtain
\[
 \sum_b\ddot H_b=2\sum_jm_j^2\sum_b b'(\theta_j)^2
 =2\sum_jm_j^2\left(\frac{1-|\sigma|^2}{|x_j-\sigma|^2}\right)^2>0,
\]
where the last equality follows by differentiating \(B\) on the
circle. This contradicts the second derivative test for \(J+\delta H\)
along the two feasible lines.

\smallskip
\noindent\emph{Counting contacts.}
The polynomial \(A(z)\prod_j(z-x_j)^2\) has degree \(2N\)
with leading coefficient \(-n\) and no cancellation at the nodes.
Its zeros are all on the circle by the preceding argument and reflection.
The same holds in a limit as \(\delta\downarrow0\) by continuity of
polynomial roots. On each gap \(h'\) tends to infinity at both ends,
and \(U_j''=U_j^2+C_j^2U_j>0\). Hence \(h'-n\) has at most two zeros
there counted with multiplicity, a tangency counting twice.
All \(N\) gaps must attain this count. Normalizing the limiting
function preserves both the gap condition and the masses.
\end{proof}

\section{The inverse phase}\label{sec:inverse}

Fix the maximizer of Proposition~\ref{prop:selection}. In the scaled
angle \(x=n\theta\) write
\[
 T=2\pi n,\qquad u_j=n\theta_j,\qquad m=\sum_jm_j .
\]
Define in the upper half-plane \(\HH=\{z:\im z>0\}\)
\begin{equation}\label{eq:Q}
 Y(z)=-\sum_jm_j\cot\frac{z-u_j}{2n},\qquad Q(z)=z-Y(z).
\end{equation}
The function \(Y\) is \(T\)-periodic, has positive imaginary part
in \(\HH\), and satisfies
\[
 e^{iY(z)}=f(e^{iz/n}),\qquad Y(z)\longrightarrow im
 \quad(\im z\longrightarrow\infty).
\]
Both \(Y\) and \(Q\) extend meromorphically across the line. Put
\(s(x)=Y'(x)=h'(x/n)/n\), with \(s=+\infty\) at the poles.
In each gap \(s\) is strictly convex with positive second derivative
and has minimum at most one. Thus each component of \(\{s>1\}\)
is bounded and contains exactly one pole. A gap with minimum one
separates two components even though their closures meet.

\subsection{The branch in the upper half-plane}

For each \(q\in\HH\) there is a unique \(X(q)\in\HH\) such that
\(Q(X(q))=q\). To prove this, take the root \(g=f^{1/n}\) positive
at zero, so \(g(e^{iz/n})=e^{iY(z)/n}\) by the limit at imaginary
infinity. Set \(\lambda=e^{iq/n}\). The equation
\[
 \omega=\lambda g(\omega)
\]
has exactly one root in \(\D\), simple by Rouché's theorem on every
circle of radius in \((|\lambda|,1)\). The root is nonzero. Choose
\(z\in\HH\) with \(e^{iz/n}=\omega\) and put \(X=q+Y(z)\), independent
of the choice by periodicity. Then \(e^{iX/n}=\omega\), so
\(Y(X)=Y(z)\), proving existence. Every solution gives the same
\(\omega\) and hence the same \(X\). The simple root varies
holomorphically, and local logarithms show that \(X\) is holomorphic.
Uniqueness gives \(X(q+T)=X(q)+T\).

\subsection{The boundary graph}

For \(y>0\) put
\begin{equation}\label{eq:ratio}
 D(x,y)=\frac{\im Y(x+iy)}y
 =\sum_j m_j\frac{\sinh(y/n)}
 {y(\cosh(y/n)-\cos((x-u_j)/n))}.
\end{equation}
At fixed \(x\) this decreases from \(s(x)\) to zero, with strictly
negative derivative. In fact the derivative of
\(\sinh b/[b(\cosh b-a)]\), for \(b>0\) and \(-1\le a\le1\), has
numerator
\[
 b(1-a\cosh b)-\sinh b(\cosh b-a)
 \le (1+\cosh b)(b-\sinh b)<0 .
\]
The maximum in \(a\) is at \(-1\) since \(b\cosh b>\sinh b\).

Define \(w(x)\) by \(D(x,w(x))=1\) when \(s(x)>1\), and set
\(w(x)=0\) otherwise. It is \(T\)-periodic and real analytic where
positive, including above poles. It is bounded since
\(\im Y(x+iy)\le m\coth(y/(2n))\), and continuous also at its zeros
since a positive limiting height there would contradict strict
decrease of \(D\). Thus \(\im Q>0\) in \(\HH\) exactly above the
graph \(x+iw(x)\). On the graph put
\[
 \chi(x)=Q(x+iw(x))\in\R.
\]
Where \(w>0\), the Cauchy--Riemann equations give
\[
 \re Q'(x+iw)=-w\,\partial_yD(x,w)>0,\qquad
 \chi'(x)=\frac{|Q'(x+iw)|^2}{\re Q'(x+iw)}>0.
\]
The second formula follows by setting the imaginary part of
\(Q'(x+iw)(1+iw')\) equal to zero. Where \(s<1\) we have
\(\chi'=1-s>0\). The remaining points \(s=1\) are finite in each
period. Continuity and \(\chi(x+T)=\chi(x)+T\) now make \(\chi\)
an increasing homeomorphism of the line.

The inverse \(X\) extends continuously to \(\R\), with
\begin{equation}\label{eq:boundary}
 X(\chi(x))=x+iw(x).
\end{equation}
Indeed \(Y\) is bounded on and above the graph by periodicity,
separation from its poles and its limit at infinity. Thus
\(X(q)-q=Y(X(q))\) is bounded. As \(q\) approaches a finite real
point from above, all subsequential limits of \(X(q)\) are on or
above the graph with \(\im Q=0\). The homeomorphism \(\chi\)
identifies the unique such point over the given real value.

Write \(v(q)=\im X(q)\) on \(\R\). To each component \((a,b)\) of
\(\{s>1\}\) associate the interval
\[
 I=(\chi(a),\chi(b)).
\]
Let \(\ints\) be the resulting family, including all translates by
\(T\). These are the components of \(\{v>0\}\). Away from their
endpoints \(Q'(X(q))\) has positive real part, so the inverse
extends holomorphically through the line there, with
\[
 \rho(q)=\re X'(q)=\re\frac1{Q'(X(q))}>0 .
\]
At endpoints we may set \(\rho=0\).

\subsection{Endpoint behavior and the coefficient}

At an endpoint \(q_0=\chi(a)\) the function \(Q(z)-q_0\) has a zero
at \(a\) of order \(d=2\) if \(s'(a)\ne0\) and \(d=3\) otherwise,
since \(s''(a)>0\). The same holds at \(b\). Locally
\(Q(z)-q_0=\phi(z)^d\) for a holomorphic coordinate \(\phi\) vanishing
at the endpoint, obtained by taking a root of the nonvanishing factor.
Every inverse \(U(q)\) tending to that endpoint therefore satisfies
\begin{equation}\label{eq:powers}
 U(q)-U(q_0)=O(|q-q_0|^{1/d}),\qquad
 U'(q)=O(|q-q_0|^{1/d-1}).
\end{equation}
In particular the derivative bound \(O(|q-q_0|^{-2/3})\) for \(X\)
holds uniformly in a small upper half-disk. This treats the cubic
contact from both adjacent intervals.

\begin{lemma}\label{lem:moment}
On any real interval \(E\) of length \(T\),
\begin{equation}\label{eq:moment}
 \int_E\rho(q)\cos q\dr q=-\pi n M_n .
\end{equation}
\end{lemma}
\begin{proof}
On a horizontal segment from \(q_0\in\HH\) to \(q_0+T\), use \(z=X(q)\)
to get
\[
 \int_{q_0}^{q_0+T}X'(q)e^{-iq}\dr q
 =\int_{X(q_0)}^{X(q_0)+T}e^{-iz}f(e^{iz/n})\dr z=T a_n.
\]
The image path lies in \(\HH\) and can be replaced by the straight
segment by holomorphy. The Taylor series there converges uniformly
and only the term of degree \(n\) contributes. The integral with
\(e^{iq}\) instead of \(e^{-iq}\) is zero by periodicity and
translation to imaginary infinity, since \(X'=1/Q'(X)\to1\).
For both integrals we can let the height tend to zero by
\eqref{eq:powers}, with local majorants
\(C|\re q-q_0'|^{-2/3}\) at the finitely many real endpoints \(q_0'\).
Taking half the real part of the sum proves \eqref{eq:moment}.
\end{proof}

\section{One inverse branch for each atom}\label{sec:slits}

The moment \eqref{eq:moment} uses only the branch above the graph.
To constrain its density we also invert \(Q\) below the graph.
For \(I=(\chi(a),\chi(b))\in\ints\), let \(u\) be the pole in
\((a,b)\) and set
\[
 \Omega_I=\{x+iy:a<x<b,\ |y|<w(x)\}.
\]

\begin{figure}[!hb]
\centering
\setlength{\unitlength}{1pt}
\begin{picture}(402,114)
\small
\put(3,56){\vector(1,0){180}}
\put(185,59){\(z\)}
\put(29,56){\circle*{3}}
\put(158,56){\circle*{3}}
\put(86,56){\circle{5}}
\put(18,44){\(a\)}
\put(164,44){\(b\)}
\put(83,61){\(u\)}
\thicklines
\qbezier(29,56)(29,96)(94,96)
\qbezier(94,96)(158,96)(158,56)
\qbezier(29,56)(29,16)(94,16)
\qbezier(94,16)(158,16)(158,56)
\put(94,96){\circle*{4}}
\put(94,16){\circle*{4}}
\put(94,106){\makebox(0,0){\(X(t)\)}}
\put(94,5){\makebox(0,0){\(\overline{X(t)}\)}}
\put(94,79){\makebox(0,0){\(\im Q<0\)}}
\put(94,34){\makebox(0,0){\(\im Q>0\)}}
\put(204,56){\vector(1,0){33}}
\put(220,67){\makebox(0,0){\(Q\)}}
\thinlines
\put(254,56){\vector(1,0){138}}
\put(394,59){\(q\)}
\put(272,55){\rule{100pt}{2pt}}
\put(272,56){\circle*{4}}
\put(372,56){\circle*{4}}
\put(322,56){\circle*{4}}
\put(272,44){\makebox(0,0){\(\chi(a)\)}}
\put(372,44){\makebox(0,0){\(\chi(b)\)}}
\put(322,44){\makebox(0,0){\(t\)}}
\put(322,78){\vector(0,-1){17}}
\put(322,89){\makebox(0,0){\(\im q>0\)}}
\end{picture}
\caption{The region \(\Omega_I\) and its slit, schematically.
Both arcs map onto \(\overline I\). As \(q\) tends to \(t\in I\) from above,
the preimage inside \(\Omega_I\) approaches the lower arc.}
\label{fig:slit}
\end{figure}

\begin{lemma}\label{lem:slit}
There is a holomorphic inverse \(X_I:\C\setminus\overline I\to\Omega_I\)
of \(Q\), real on \(\R\setminus\overline I\), with \(X_I(\infty)=u\).
Writing \(h_I=X_I'\), its upper boundary values on \(I\) satisfy
\begin{equation}\label{eq:trace}
 X_I(q)=\overline{X(q)},\qquad h_I(q)=\overline{X'(q)}.
\end{equation}
The inverse extends continuously to each endpoint of the slit, and
\(h_I(q)=O(|q-q_0|^{-2/3})\) near either endpoint \(q_0\), uniformly
off the slit. At infinity \(h_I(q)=O(|q|^{-2})\).
\end{lemma}

\begin{proof}
The two boundary arcs of \(\Omega_I\) are parametrized by \(X(t)\)
and \(\overline{X(t)}\) for \(t\in\overline I\). They are rectifiable
by \eqref{eq:powers}, and one can use the local root coordinates there
to parametrize each arc regularly up to its ends. The image under
\(Q\) runs along \(\overline I\) and back. Its winding number about
every \(q\notin\overline I\) is zero. Since \(\Omega_I\) contains just
one simple pole, the argument principle gives exactly one solution of
\(Q(z)=q\) there counted with multiplicity. This proves simplicity and
defines \(X_I\) holomorphically. Uniqueness gives conjugate symmetry.
Inversion at the simple pole gives a holomorphic extension at infinity
with value \(u\), proving the decay of \(h_I\).

For \(q\in I\), the point \(\overline{X(q)}\) on the lower arc is a
simple preimage by \(\re Q'>0\) there. Just inside this arc
\(\im Q>0\), and just outside \(\im Q<0\), by \eqref{eq:ratio} and
reflection. Thus the local inverse there agrees with \(X_I\) in
the upper half-plane (Figure~\ref{fig:slit}). Conjugating the primary inverse across the real
axis gives exactly this local inverse, proving \eqref{eq:trace}.

As \(q\) tends to either endpoint, a cluster point in
\(\overline{\Omega_I}\) cannot be the pole, and cannot be nonreal in
the interior by the strict signs of \(\im Q\). On the two real
subintervals \((a,u)\) and \((u,b)\), the map \(Q\) decreases onto
\((-\infty,\chi(a))\) and \((\chi(b),\infty)\), respectively.
Thus no real interior point is possible either. The boundary has just
one preimage of each endpoint, so \eqref{eq:powers} applies to \(X_I\).
\end{proof}

\subsection{An identity for the density}

Away from the endpoints,
\begin{equation}\label{eq:density}
 \rho(q)+\sum_{I\in\ints}\re h_I(q)=1 .
\end{equation}
In fact the bounded harmonic function \(\im(X(z)-z)\) in \(\HH\)
has boundary values \(v\), and the bounded harmonic function
\(-\im X_I(z)\) has boundary values \(v\ind_I\) by
Lemma~\ref{lem:slit}. Both are the Poisson extensions of their boundary
data. Here uniqueness for bounded harmonic functions follows, for
example, by mapping to the disk and applying the Poisson formula on
concentric circles, since the possible exception at infinity is a
single boundary point. As \(v=\sum_{I\in\ints}v\ind_I\), we can sum the
Poisson integrals and then differentiate in the vertical direction.
The derivative of the Poisson kernel is \(O((1+t^2)^{-1})\) in the
integration variable \(t\), locally uniformly in the half-plane, and
the boundary data have disjoint supports up to endpoints. We obtain
\[
 \re X'(z)-1=-\sum_{I\in\ints}\re h_I(z).
\]
There are only \(N\) intervals modulo \(T\), and uniqueness gives
\(X_{I+T}(z)=X_I(z-T)+T\). The quadratic decay of the derivatives
gives uniform convergence of the distant translates near any fixed
compact part of the line. Taking limits from above gives \eqref{eq:density}.

\subsection{Averages from the exterior of an interval}

For any bounded open interval \(I=(l,r)\) set
\[
 W(t)=\sqrt{(t-l)(r-t)}\quad(t\in I),\qquad
 S(t)=\sqrt{(t-l)(t-r)}\quad(t\notin\overline I).
\]
For bounded continuous \(F:\R\to\R\) define
\begin{equation}\label{eq:H}
 H_I F(x)=\frac{W(x)}{\pi}\int_{\R\setminus\overline I}
        \frac{F(t)}{|t-x|S(t)}\dr t\quad(x\in I),
 \qquad H_I F=F\quad\text{off }I .
\end{equation}
The kernel is positive and has unit mass. Indeed put \(c=(l+r)/2\),
\(h=(r-l)/2\), \(z=(x-c)/h\), and substitute \(t=c\pm h\cosh u\).
The resulting mass is
\[
 \frac{\sqrt{1-z^2}}{\pi}\int_0^\infty
 \frac{2\cosh u}{\cosh^2 u-z^2}\dr u=1
\]
by the change of variable \(\sinh u\). The average is smooth inside
\(I\) by differentiation on compact subintervals. It extends
continuously to each endpoint since the mass outside any neighborhood
of that endpoint tends to zero by \eqref{eq:H}.

\begin{proposition}\label{prop:balance}
Cut a period \(E=[q_0,q_0+T]\) at a zero \(q_0\) of \(v\), and let
\(\ints_E\) be the intervals in \(\ints\) contained in \(E\). For
every continuous \(T\)-periodic real function \(F\),
\begin{equation}\label{eq:balance}
 \int_E F=\int_E \rho F
        +\sum_{I\in\ints_E}\int_I\rho(F-H_IF).
\end{equation}
\end{proposition}

\begin{proof}
For each \(I=(l,r)\in\ints_E\), take
\(B(z)=\sqrt{(z-l)(z-r)}\) on the slit plane with \(B(z)\sim z\)
at infinity. Its upper boundary value is \(iW\) on \(I\) and
\(\operatorname{sgn}(t-c)S(t)\) on the exterior.
The upper minus lower jump of \(Bh_I\) on the slit is
\(2iW\rho\) by \eqref{eq:trace} and conjugate symmetry.
At distance \(d\) from an endpoint \(Bh_I=O(d^{-1/6})\),
and at infinity \(Bh_I=O(1/z)\). Cauchy's formula therefore gives
for real \(t\notin\overline I\)
\[
 B(t)h_I(t)=\frac{1}{\pi}\int_I\frac{W(x)\rho(x)}{x-t}\dr x .
\]
Indeed, in a large disk with the slit removed, the upper edge runs
from left to right. The endpoint circles and outer circle vanish in
the limit by the displayed growth bounds, and on compact subarcs
the traces are analytic from each side.
Since the sign of \(B(t)\) is opposite to that of \(x-t\),
\[
 h_I(t)=-\frac1\pi\int_I\frac{W(x)\rho(x)}{|x-t|S(t)}\dr x .
\]
The interior trace has real part \(\rho\). Integrating both pieces
against \(F\) yields
\begin{equation}\label{eq:slitaverage}
 \int_{\R}F\re h_I=\int_I\rho(F-H_I F).
\end{equation}
Fubini's theorem applies since the exterior kernel has unit mass
and \(\rho\) is integrable on \(I\). Finally multiply
\eqref{eq:density} by \(F\) and integrate on \(E\). For each
\(I\in\ints_E\) the contributions of all its translates combine
into the left side of \eqref{eq:slitaverage} by periodicity of \(F\).
This regrouping is absolutely convergent by Lemma~\ref{lem:slit}.
\end{proof}

\section{The model and the coefficient deficit}\label{sec:model}

To extract a bound from \eqref{eq:balance}, take \(F=\psi-\cos\)
with \(\psi\) continuous and \(2\pi\)-periodic of mean \(1/e\).
Using \eqref{eq:moment} gives
\begin{equation}\label{eq:deficit}
 \pi n\left(\frac2e-M_n\right)
 =\int_{E\cap\{v=0\}}\rho\psi
   +\sum_{I\in\ints_E}\int_I\rho\,K_I,\qquad
 K_I=F+\psi-H_I F .
\end{equation}
We seek \(\psi\ge0\) with \(K_I\ge0\) for every bounded interval.
For these nonnegative terms to give zero deficit, \(\psi\) must vanish
on the interiors of the gaps between the intervals, and \(K_I\) must
vanish throughout each \(I\).
To construct such a test for \eqref{eq:model}, observe that its scaled
phase is the one-atom phase
\[
 Y_*(z)=-\cot(z/2),\qquad Q_*(z)=z+\cot(z/2),
 \qquad e^{iY_*(z)}=f_*(e^{iz/n}).
\]
Sections~\ref{sec:inverse} and~\ref{sec:slits} apply to this phase with
period \(2\pi\) and unit mass at zero. These constructions require
only the atomic formula and the gap condition, which follows here from
\(Y_*'(\pi)=1/2\). We do not yet use extremality of the model. Write \(X_*\) for the primary
inverse. The component of \(\{Y_*'>1\}\) about zero is
\((-\pi/2,\pi/2)\), since \(Y_*'=1/(1-\cos z)\). Hence
\[
 R=1+\pi/2,\qquad K=(-R,R),\qquad
 \{q\in\R:\im X_*(q)>0\}=\bigcup_{k\in\Z}(K+2\pi k).
\]
Write \(X_{*,I}\) for its second branch at each such interval \(I\).

The sine of an inverse \(U\) of \(Q_*\) has a useful cancellation.
Since \(Q_*'(z)=-\cos z/(1-\cos z)\), we have
\begin{equation}\label{eq:cancel}
 (\sin U)'=\cos U-1 .
\end{equation}
Thus the derivative remains continuous up to the endpoints even where
\(U'\) is singular. For upper traces this follows by integrating the
derivative on horizontal segments and taking their heights to zero.

\begin{samepage}
\begin{proposition}[Interval comparison]\label{prop:comparison}
Define the real functions
\begin{equation}\label{eq:test}
 \psi(q)=e^{-1}\im\sin X_*(q),\qquad F(q)=\psi(q)-\cos q .
\end{equation}
They are even and \(2\pi\)-periodic, with mean \(1/e\). The function
\(\psi\) is positive on the translates \(K+2\pi k\) and zero elsewhere.
For every bounded open interval \(I=(l,r)\), \(l<r\),
\begin{equation}\label{eq:comparison}
 K_I(x)=F(x)+\psi(x)-H_I F(x)\ge0\qquad(x\in I).
\end{equation}
Equality holds throughout \(I\) if and only if \(I=K+2\pi k\)
for some \(k\in\Z\).
\end{proposition}
\end{samepage}

We first establish the properties of the test functions and then
prove the interval inequality in Section~\ref{sec:comparison}.
The symmetry \(X_*(-\bar q)=-\overline{X_*(q)}\) follows from the
corresponding symmetry of \(Q_*\) and uniqueness. Translation adds
\(2\pi\) to \(X_*\). On \(K\) write \(X_*(q)=x+iy\). Then
\(|x|<\pi/2\), \(y>0\), and
\begin{equation}\label{eq:profile}
 \cos x=\cosh y-\frac{\sinh y}{y},\qquad
 q=x+\frac{y\sin x}{\sinh y},\qquad
 e\psi(q)=\cos x\sinh y.
\end{equation}
These follow by equating imaginary and real parts in \(Q_*(x+iy)=q\).
They give the asserted sign. For \(0<q<R\), \(x\) increases from
zero to \(\pi/2\) by \eqref{eq:boundary}, and \(y\) decreases to
zero. Indeed \(\cosh y-\sinh y/y\) is strictly increasing for \(y>0\)
by its power series.

To compute the mean, consider
\begin{equation}\label{eq:Z}
 Z(q)=i\cos q-e^{-1}\sin X_*(q)\qquad (q\in\HH).
\end{equation}
The inverse equation gives, uniformly as \(\im q\to\infty\),
\[
 X_*(q)=q+i+2ie^{-1}e^{iq}+O(e^{-2\im q}).
\]
Indeed \(X_*-q\to i\), and substitution into
\(Y_*(z)=i(1+2e^{iz}+O(e^{-2\im z}))\) first gives an error
\(O(e^{-\im q})\) in \(X_*-q-i\), then the expansion above.
It follows that
\(\sin X_*(q)=ie\,e^{-iq}/2+i+O(e^{-\im q})\).
Thus \(Z\) is bounded, periodic, continuous up to the real line,
and tends to \(-i/e\). Its mean on horizontal segments of length
\(2\pi\) is independent of height by Cauchy's theorem. Taking the
negative imaginary part on the boundary gives the mean \(1/e\)
of \(F\) and hence of \(\psi\).

\section{Comparison on an arbitrary interval}\label{sec:comparison}

The integral in \(H_I\) samples the exterior of \(I\). We first express
the difference in \eqref{eq:comparison} by a divided difference
\emph{inside} \(I\). To do this, we cancel the real trace of \(Z\)
on the central model interval using the second inverse there.

\subsection{A formula using the two sines}

Let \(\psi_0=\psi\ind_K\). The bounded holomorphic function
\[
 C(q)=Z(q)+e^{-1}\sin X_{*,K}(q)
\]
has upper boundary trace \(L-iJ\), where
\begin{equation}\label{eq:L}
 J=F+\psi_0,\qquad
 L(t)=e^{-1}\re\bigl(\sin X_{*,K}(t)-\sin X_*(t)\bigr).
\end{equation}
This follows from \eqref{eq:trace} and reality of \(X_{*,K}\)
outside the slit. The function \(L\) is odd since both inverses respect
\(z\mapsto-\bar z\) by uniqueness. It vanishes on \([-R,R]\)
and is continuously differentiable by
\eqref{eq:cancel}. For \(t>R\) let \(\xi(t)=X_{*,K}(t)\), the unique
solution of \(t=\xi+\cot(\xi/2)\) in \((0,\pi/2)\), and set
\(\xi(R)=\pi/2\). Then
\begin{equation}\label{eq:Lright}
 eL(t)=\sin\xi(t)-\re\sin X_*(t),\qquad
 eL'(t)=\cos\xi(t)-\re\cos X_*(t).
\end{equation}
In particular \(L\) increases strictly on \([R,2\pi-R]\), since
there \(X_*\) is real with values in \([\pi/2,3\pi/2]\).

\begin{lemma}\label{lem:primitive}
For \(x\in I=(l,r)\),
\begin{equation}\label{eq:primitive}
 K_I(x)=\psi(x)-\psi_0(x)+H_I\psi_0(x)
  +\frac{W(x)}{\pi}\int_I\frac{L(t)-L(x)}{(t-x)W(t)}\dr t .
\end{equation}
\end{lemma}
\begin{proof}
Use the same square root \(B(z)=\sqrt{(z-l)(z-r)}\) as in
Proposition~\ref{prop:balance}. On an upper half-disk of large radius
integrate
\[
 \frac{C(z)-L(x)}{B(z)(z-x)}
\]
with small semicircles indented above \(l,r,x\). The large arc tends
to zero by boundedness of \(C\), and the two endpoint arcs vanish
by the inverse square root bound. For fixed indentations the real
segments may be approached from above by continuity. The clockwise
indentation at \(x\) contributes in the limit
\[
 -i\pi\frac{C(x)-L(x)}{iW(x)}=\frac{i\pi J(x)}{W(x)}.
\]
The imaginary part of the integrand on \(I\) is
\(-(L(t)-L(x))/((t-x)W(t))\), integrable even at \(x\).
On the exterior it is \(-J(t)/(|t-x|S(t))\).
Thus taking imaginary parts gives
\[
 J(x)-H_I J(x)=
 \frac{W(x)}{\pi}\int_I\frac{L(t)-L(x)}{(t-x)W(t)}\dr t .
\]
Substituting \eqref{eq:L} gives \eqref{eq:primitive}.
\end{proof}

For \(I=K\) all terms on the right of \eqref{eq:primitive} vanish.
Translations give the same conclusion on \(K+2\pi k\). This implies
\begin{equation}\label{eq:ceiling}
 F\le1\quad\text{on }\R.
\end{equation}
In fact, if the periodic function \(F\) had a maximum in a model
interval \(I\), then \(H_I F=F+\psi\) there would exceed the
maximum at that point, contradicting the unit mass in \eqref{eq:H}.
Elsewhere \(F=-\cos\le1\).

\subsection{Control beyond the central interval}

The function \(L\) can change sign far from \(K\). The following
estimate is the only global sign information about its right tail
that we need. We prove it in Appendix~\ref{sec:abel}.
The shift by \(4\) will let us use decreasing weights at all points of
the central interval and the neighboring gaps, since \(2\pi-R<4\).
\begin{lemma}[Abel estimate]\label{lem:abel}
For every \(b>R\),
\begin{equation}\label{eq:abel}
 \mathcal B(b)=\int_R^b\frac{L(t)}{(t+4)\sqrt{b-t}}\dr t>0 .
\end{equation}
\end{lemma}

\begin{lemma}\label{lem:tail}
If \(l<x<R<r\) and \(x\ge-4\), then
\[
 \int_R^r\frac{L(t)}{(t-x)W(t)}\dr t>0.
\]
If \(l<-R<x<r\) and \(x\le4\), the analogous integral over
\((l,-R)\) is positive.
\end{lemma}

\begin{proof}
Put \(p_0(t)=L(t)/(t+4)\). For \(R<d<b\), the Abel estimate gives
\begin{equation}\label{eq:prefix}
 \int_R^d\frac{p_0(t)}{\sqrt{b-t}}\dr t
 =\frac{\sqrt{b-d}}{\pi}
    \int_R^d\frac{\mathcal B(u)}{(b-u)\sqrt{d-u}}\dr u>0 .
\end{equation}
Indeed, insert \eqref{eq:abel} on the right and interchange the
integrals, using
\[
 \int_t^d\frac{\dr u}{(b-u)\sqrt{(u-t)(d-u)}}
 =\frac{\pi}{\sqrt{(b-t)(b-d)}} .
\]
This evaluation follows by \(u=t+(d-t)\sin^2\theta\) and then
\(\tan\theta\). Applying it to \(|p_0|\) justifies the interchange.
At \(d=b\) the left side of \eqref{eq:prefix} is positive by
Lemma~\ref{lem:abel} itself.

Take \(b=r\). The required integrand is \(p_0(t)/\sqrt{r-t}\)
multiplied by
\[
 A(t)=\frac{t+4}{(t-x)\sqrt{t-l}}.
\]
This is positive and decreasing on \([R,r]\), since
\(A'/A=1/(t+4)-1/(t-x)-1/(2(t-l))<0\).
Integrating by parts against the positive primitive in
\eqref{eq:prefix} proves the result. Reflection \(t\mapsto-t\)
and oddness of \(L\) prove the left-tail assertion.
\end{proof}

\subsection{Points of positive model height}

Both \(F\) and \(\psi\) are even and \(2\pi\)-periodic. Thus translating
the point and the interval together by \(2\pi k\), or reflecting
both in the origin, preserves \(K_I(x)\) with the corresponding
change of interval. Suppose first \(x\in I\cap K\). In
\eqref{eq:primitive}, the first difference vanishes and \(L(x)=0\).
The integral over each nonempty component of \(I\setminus[-R,R]\)
is strictly positive by Lemma~\ref{lem:tail} and \(|x|<R<4\). If \(I\) omits a portion of \(K\) of positive length,
then \(H_I\psi_0(x)>0\). Thus \(K_I(x)\ge0\), strictly unless \(I=K\).
The same holds on each translated interval in its own coordinates.
Continuity gives nonnegativity at all model endpoints inside \(I\).

\subsection{Points in the gaps}

The remaining argument localizes any putative negative minimum close
to an endpoint of \(I\). By \eqref{eq:H}, \(K_I\) extends continuously
to \(\overline I\) with endpoint values \(\psi\ge0\). A negative
minimum would therefore occur at a point \(x\in I\) in an open gap
between model intervals. By symmetry arrange \(R<x\le\pi\). At
\(\pi\) the minimum cannot be negative by \eqref{eq:ceiling}.
Thus \(R<x<\pi\). Since \(F=-\cos\) and \(\psi=0\) near \(x\),
\[
 H_I F(x)>-\cos x,\qquad (H_I F)'(x)=\sin x .
\]
Let \(a=x-l\) and \(b=r-x\). The logarithmic derivative in \(x\) of
the kernel in \eqref{eq:H} is
\[
 \frac{1}{2a}-\frac{1}{2b}+\frac{1}{t-x},
\]
of modulus at most \((1/a+1/b)/2\) on the exterior. Applying this
bound to \(H_I(1-F)\) and using \eqref{eq:ceiling} gives
\[
 \sin x\le \tfrac12(1/a+1/b)(1-H_I F(x))
     <\frac{1+\cos x}{\min(a,b)} .
\]
Consequently
\[
 \min(a,b)<\cot(x/2)\le\cot(R/2)<3/10 .
\]
For the last bound, \(R/2=\pi/4+1/2\) and
\(\tan(1/2)\ge1/2+(1/2)^3/3>7/13\), by integrating
\(\tan'=1+\tan^2\).

If \(b<3/10\) keep the coordinates. Otherwise reflect the point and
interval by \(t\mapsto 2\pi-t\). Denoting the resulting point and
interval again by \(x\) and \((l,r)\), we have
\begin{equation}\label{eq:gap}
 R<x<2\pi-R<4,\qquad x<r<x+3/10.
\end{equation}
We claim \(L\) is nondecreasing on \([-R,r]\). We have already shown
this up to \(2\pi-R\). For
\(2\pi-R\le q\le2\pi-R+3/10\) put \(q'=2\pi-q\). The height \(y\)
in \eqref{eq:profile} at \(q'\in[R-3/10,R]\) is less than one.
Indeed, at height one the corresponding positive phase value is
\[
 \arccos(e^{-1})+\frac{\sqrt{1-e^{-2}}}{\sinh 1}
 <5/4+1<R-3/10 .
\]
Here the height at zero exceeds one by \eqref{eq:profile}, and
\(\cos(5/4)\le1-(5/4)^2/2+(5/4)^4/24<1/3<e^{-1}\).
Hence by symmetry and \eqref{eq:profile}
\[
 1-\re\cos X_*(q)\ge 1-e^{-1}\cosh1=(1-e^{-2})/2>3/7 .
\]
Also \(\xi(q)<9/10\) since
\(9/10+\cot(9/20)<9/10+20/9<\pi<q\) and \(Q_*\) decreases on
\((0,\pi/2)\). Thus \(1-\cos\xi(q)<81/200<3/7\), proving \(L'(q)>0\)
by \eqref{eq:Lright}.

Now apply \eqref{eq:primitive} in the coordinates \eqref{eq:gap}.
The terms outside the integral are nonnegative. The divided difference
on \(I\cap[-R,r]\) is nonnegative by the monotonicity just proved.
If \(l<-R\), then on \((l,-R)\) the part with numerator \(-L(x)\)
is positive since \(L(x)>0\) and \(t-x<0\). The part with numerator
\(L(t)\) integrates to a positive number by Lemma~\ref{lem:tail}
since \(x<4\). This rules out a negative minimum.

Finally, an interval meeting no open model interval lies in a single
closed gap. We can translate that gap to \([R,2\pi-R]\). There \(L\)
is strictly increasing and \eqref{eq:primitive} is strictly positive.
Together with the strictness on the open model intervals, this proves
Proposition~\ref{prop:comparison}.

\section{The bound and all equality cases}\label{sec:equality}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Proposition~\ref{prop:comparison} makes every term on the right of
\eqref{eq:deficit} nonnegative. Hence \(M_n\le2/e\), and
\eqref{eq:model} forces equality. We next identify the selected
maximizer and then remove the selection.

\smallskip
\noindent\emph{Coincidence of intervals.}
Since \(\rho>0\) and \(K_I\) is continuous inside \(I\), each
\(K_I\) must vanish throughout \(I\). Every interval of \(\ints\)
is therefore a model interval \(K+2\pi k\). No model interval can
be missing. Its interior would lie in \(\{v=0\}\) with
\(\rho\psi>0\), contradicting the first term of \eqref{eq:deficit}
by periodicity. Thus the positive sets of \(v\) and \(\im X_*\)
on the line coincide, and \(N=n\) since there are \(n\) model
intervals per period \(T\).

\smallskip
\noindent\emph{Coincidence of heights.}
Put \(D=X-X_*\), a bounded holomorphic function on \(\HH\) continuous
up to the real line. If the periodic function \(u=\im D|_{\R}\)
has a positive maximum \(m_0\), it occurs at a point \(x\) in a
common interval \(I\). Consider
\[
 B_I=D-X_I+X_{*,I}.
\]
This is bounded and holomorphic in \(\HH\). Its boundary imaginary
part is \(u+u\ind_I\) by \eqref{eq:trace}, so the Poisson formula
gives \(\im B_I\le2m_0\) in \(\HH\), with equality at \(x\) on
the boundary. On \(I\), \(B_I=D-\overline D\) is purely imaginary.
Schwarz reflection therefore extends its imaginary part evenly
across the interval. The point \(x\) becomes an interior maximum,
forcing constancy by the strong maximum principle. This contradicts
\(\im B_I\le m_0\) on the exterior of \(I\). Applying the same
argument to \(-D\), with the signs of the two slit branches reversed,
shows \(u=0\).

It follows by the Poisson formula that \(D\) is a real constant.
At imaginary infinity \(X(q)-q\to im\) and \(X_*(q)-q\to i\).
Thus the real constant equals \(i(m-1)\), forcing \(m=1\) and then \(D=0\). The inverse equations then give \(Y=Y_*\)
on the open image of \(X\), hence throughout \(\HH\).
The selected function is \(f_*\). In particular each mass is \(1/n\),
since the residues of \(Y\) and \(Y_*\) at their common poles are
\(-2nm_j\) and \(-2\), respectively.

\smallskip
\noindent\emph{Removing the selection.}
Every normalized maximizer has \(n\) atoms by minimality of \(N\)
and Lemma~\ref{lem:atomic}. The selected one maximizes the
nonnegative function \(H\) and has \(H=0\). Thus every such maximizer
has masses \(1/n\), giving \(a_0=e^{-1}\). Averaging
\eqref{eq:tau} at \(2\pi j/n\), \(0\le j<n\), now gives
\(M_n-2a_0=0\). Nonnegativity forces these \(n\) points to be
zeros. By Lemma~\ref{lem:atomic} they exhaust the zeros and give
the full support. Finally,
\[
 \frac1n\sum_{x^n=1}\frac{x+z}{x-z}
 =1+2\sum_{k\ge1}z^{kn}=\frac{1+z^n}{1-z^n}.
\]
Every normalized maximizer is therefore \(f_*\). Undoing the two
rotations gives precisely the functions in the theorem, whose
coefficients were computed after \eqref{eq:model}.
\end{proof}

\appendix
\section{The Abel estimate}\label{sec:abel}

We prove Lemma~\ref{lem:abel}. In this appendix write \(X=X_*\) and
put
\[
 p(t)=\re\sin X(t),\qquad s(t)=\sin\xi(t)\quad(t\ge R),
\]
using \(p\) also on the whole line. Thus \(p\) is odd and
\(2\pi\)-periodic. By \eqref{eq:Lright} it suffices to show
\begin{equation}\label{eq:abelJ}
 J(b)=\int_R^b(s(t)-p(t))k_b(t)\dr t>0,\qquad
 k_b(t)=\frac{b+4}{(t+4)\sqrt{b-t}}\qquad(b>R).
\end{equation}
The factor \(b+4\) ensures a uniform bound on the integral along
the vertical ray from \(b\). We first bound the contribution from
the positive function \(s\). For large \(b\) we estimate the
oscillatory term \(p\) by moving its integral onto two rays. All
decimals below denote rational numbers.

\subsection{The positive contribution}

On \((R,\pi)\) we have \(s>p\) by \eqref{eq:Lright} and the strict
increase of \(L\) there. On \([\pi,2\pi]\) we have \(s>0\ge p\)
by oddness, periodicity and the sign of
\(p(t)=\sin(\re X(t))\cosh(\im X(t))\) on \([0,\pi]\).
This proves \eqref{eq:abelJ} for \(R<b\le2\pi\).

For all \(t\ge R\) we claim
\begin{equation}\label{eq:slower}
 s(t)\ge\frac2t+\frac2{t^3}.
\end{equation}
Indeed \(s=2/(t-\xi+\tan(\xi/2))\), and
\[
 t\bigl(\xi-\tan(\xi/2)\bigr)=\xi^2+2\xi\cot\xi-1\ge1 .
\]
The expression \(\xi^2+2\xi\cot\xi-1\) tends to one as \(\xi\downarrow0\)
and has derivative \(2\cot\xi(1-\xi\cot\xi)\ge0\) on \((0,\pi/2]\).
It follows that \(s\ge2/(t-1/t)\), proving \eqref{eq:slower}.

For \(b\ge2\pi\), set
\[
 A(b)=\int_\pi^b\frac2t k_b(t)\dr t .
\]
We will use
\begin{equation}\label{eq:Jlower}
 J(b)>0.14+A(b)-\int_\pi^b p(t)k_b(t)\dr t .
\end{equation}
To see this, on \([R,\pi]\) substitute \(t=Q_*(x)\), where
\(x=X(t)\) runs from \(\pi/2\) to \(\pi\). Then
\[
 \int_R^\pi p(t)\dr t
 =\bigl[-\cos x-\log(1-\cos x)\bigr]_{\pi/2}^{\pi}=1-\log2 .
\]
Writing \(b+4=(b-t)+(t+4)\) gives \(k_b(t)\ge2/\sqrt{t+4}\).
On \([R,\pi]\) first use \(s-p\ge0\) to replace \(k_b\) by
\(2/\sqrt{\pi+4}\). Next apply \eqref{eq:slower} on both sides of
\(\pi\), keeping the correction \(2/t^3\) through \(2\pi\).
It follows that
\begin{align*}
 &\int_R^\pi(s(t)-p(t))k_b(t)\dr t
  +\int_\pi^b(s(t)-2/t)k_b(t)\dr t\\
 &\quad\ge
 \frac{2}{\sqrt{\pi+4}}\left(2\log\frac{\pi}{R}-1+\log2\right)
 +\frac{2}{\sqrt{2\pi+4}}\left(\frac1{R^2}-\frac1{4\pi^2}\right)
 >0.14 .
\end{align*}
This proves \eqref{eq:Jlower}.

Put \(u=\sqrt{1-\pi/b}\). Partial fractions and the substitution
\(\sqrt{b-t}\) give
\begin{equation}\label{eq:A}
 A(b)=(b+4)\left(
 \frac{\atanh u}{\sqrt b}
 -\frac{\atanh\sqrt{(b-\pi)/(b+4)}}{\sqrt{b+4}}\right).
\end{equation}
The function \(A\) is increasing. In fact, splitting \(b+4\) as
above gives the alternative formula
\[
 A(b)=\frac{4\atanh u}{\sqrt b}
        +\int_\pi^b\frac{2\sqrt{b-t}}{t(t+4)}\dr t .
\]
The derivative of the integral is at least
\(2\atanh u/((b+4)\sqrt b)\), by replacing \(1/(t+4)\) by
\(1/(b+4)\) after differentiation. This differentiation is valid
since the upper endpoint term vanishes and the differentiated
singularity is of order \(-1/2\) (equivalently, integrate the
derivative first and use Fubini's theorem). Hence
\[
 A'(b)\ge\frac{2}{b\sqrt{b-\pi}}
 \left(1-\frac4{b+4}u\atanh u\right)>0.
\]
Indeed \(\atanh u\le u/\sqrt{1-u^2}\) by differentiation, and
\(4\sqrt{b/\pi}/(b+4)\le1/\sqrt\pi\). We will use the bounds
\begin{equation}\label{eq:Avalues}
 A(2\pi)>1.6,\qquad A(7.5)>1.76.
\end{equation}

\subsection{A holomorphic function with prescribed real part}

We need a holomorphic function with boundary real part \(p\) that
decays at imaginary infinity. By the expansion following \eqref{eq:Z},
\[
 V(q)=\sin X(q)-ie\cos q-i
\]
has these properties and is \(O(e^{-\im q})\) there. With \(C_1=\cosh 1\)
we show for \(t\in\R\), \(y\ge0\) that
\begin{equation}\label{eq:Vbounds}
 \begin{aligned}
 |V(t+iy)|&\le C_1 e^{-y}+(e-1-C_1)e^{-2y},\\
 V(\pi+iy)&\in i\R,\qquad \im V(\pi+iy)\ge C_1 e^{-y}.
 \end{aligned}
\end{equation}

Use disk coordinates \(z=e^{iq}\) and put
\[
 w(z)=e^{iX(q)},\qquad v_1(z)=iV(q).
\]
Periodicity makes these single valued. Both extend holomorphically
at zero with value zero and continuously to the closed disk.
By \eqref{eq:cancel}, \(V'=\cos X-1+ie\sin q\). Thus
\[
 (zv_1(z))'=iV(q)+V'(q)=w(z)+ez,\qquad
 v_1(z)=\frac{ez}{2}+\int_0^1w(tz)\dr t .
\]
The inverse equation is \(w=z\exp(-(1+w)/(1-w))\), whence
\[
 T_0(|w(z)|)\le|z|,\qquad
 T_0(u)=u\exp\left(\frac{1-u}{1+u}\right)
\]
because \(\re((1+w)/(1-w))\ge(1-|w|)/(1+|w|)\) in the disk.
The function \(T_0\) increases strictly from zero to one on
\([0,1]\), since \(1-2u/(1+u)^2>0\). On the negative radius,
\(w(-r)\) is real by symmetry and nonpositive by the inverse
equation. Equality holds in the preceding estimate there, so by
continuity
\[
 |w(z)|\le U(r)=T_0^{-1}(r)=-w(-r)\qquad(|z|=r\le1).
\]

The quotient \(U(r)/r\), extended by continuity at zero, is
increasing and convex. Indeed,
\[
 \frac{\dr}{\dr r}\frac{U(r)}r
 =\frac{2\exp(2(U-1)/(1+U))}{1+U^2},
\]
and the logarithmic derivative of the right side with respect to
\(U\) is \(4/(1+U)^2-2U/(1+U^2)\ge0\) for \(0\le U\le1\).
The same monotonicity and convexity hold for
\[
 \frac{-v_1(-r)}r=\frac e2+\int_0^1t\,\frac{U(rt)}{rt}\dr t .
\]
Its endpoint values are \(C_1\) at zero, since \(U'(0)=1/e\),
and \(e-1\) at one, since \(X(\pi)=\pi\). The integral formula
for \(v_1\), followed by the chord bound for this convex function,
therefore gives
\[
 |v_1(z)|\le -v_1(-r),\qquad
 C_1 r\le -v_1(-r)\le C_1 r+(e-1-C_1)r^2 .
\]
Taking \(r=e^{-y}\) proves \eqref{eq:Vbounds}.

\subsection{The range from \texorpdfstring{\(2\pi\)}{2 pi} to 7.5}

Two real-variable bounds suffice here. First,
\(p(t)\ge(e/2)\sin t\) on \([0,\pi]\). Indeed \(w\) maps the upper
half of the disk into itself. It has \(w'(0)=1/e>0\), and a real
value of \(w\) in the disk forces \(z\) real by the inverse equation.
Now take imaginary parts in the integral formula for \(v_1(e^{it})\)
and use \(p(t)=\im v_1(e^{it})\).

Second, \(p'(t)\le3/2\) on \([0,\pi]\). For \(0\le t\le R\) use
\eqref{eq:profile}, with \(\sinh y/y=1\) at zero, to get
\[
 \frac{\sinh y}{y}\le
 1+\frac12\left(\cosh y-\frac{\sinh y}{y}\right)
 =1+\frac{\cos x}{2}.
\]
Indeed the coefficient of \(y^{2j}\) for \(j\ge1\) on the left
is \(1/(2j+1)!\) and on the right \(j/(2j+1)!\).
Thus \(\cosh y\le1+3\cos x/2\le5/2\) and
\(p'=\re\cos X-1\le3/2\) by \eqref{eq:cancel}. On \([R,\pi]\),
\(X\) is real and the same bound follows immediately.

By oddness and periodicity, \(\int_\pi^{2\pi}(-p)\ge e\).
For \(2\pi\le b\le7.5\),
maximizing the denominator on \( -4\le t\le b\) gives
\[
 (t+4)\sqrt{b-t}\le 2(b+4)^{3/2}/(3\sqrt3).
\] On \([2\pi,b]\) use
\(p(t)\le3(t-2\pi)/2\). This gives
\[
 -\int_\pi^b p(t)k_b(t)\dr t
 \ge\frac{3\sqrt3\,e}{2\sqrt{b+4}}
    -\frac{2(b+4)(b-2\pi)^{3/2}}{2\pi+4}
 >2-3.1 .
\]
Here the second term uses
\(\int_{2\pi}^b(t-2\pi)/\sqrt{b-t}\dr t=4(b-2\pi)^{3/2}/3\).
Equations \eqref{eq:Jlower} and \eqref{eq:Avalues} and monotonicity
of \(A\) prove \(J(b)>0\) on this range.

\subsection{The two vertical rays}

Suppose \(b\ge7.5\). Continue \(k_b(q)\) from \((\pi,b)\) into
\(\HH\) using the square root positive on that interval. The
contour identity is
\begin{equation}\label{eq:rays}
 \int_\pi^b V(t)k_b(t)\dr t
  = i\int_0^\infty V(\pi+iy)k_b(\pi+iy)\dr y
    -i\int_0^\infty V(b+iy)k_b(b+iy)\dr y .
\end{equation}
Integrate on a rectangle with vertical sides at \(\pi,b\). The top
edge vanishes at large height by \eqref{eq:Vbounds}. We can lower
the bottom edge to the real line by continuity and the integrable
majorant \(O(|q-b|^{-1/2})\) at \(b\). The pole at \(-4\) lies
outside the rectangle. Figure~\ref{fig:abel-contour} shows the orientation.

\begin{figure}[!ht]
\centering
\setlength{\unitlength}{1pt}
\begin{picture}(350,133)
\small
\put(10,24){\vector(1,0){327}}
\put(324,29){\(\re q\)}
\put(45,12){\vector(0,1){107}}
\put(51,113){\(\im q\)}
\put(108,24){\circle*{4}}
\put(261,24){\circle{6}}
\put(108,9){\makebox(0,0){\(\pi\)}}
\put(261,9){\makebox(0,0){\(b\)}}
\put(79,100){\makebox(0,0){\(H\)}}
\put(85,100){\line(1,0){5}}
\put(92,100){\line(1,0){5}}
\put(99,100){\line(1,0){5}}
\thicklines
\put(111,24){\vector(1,0){92}}
\put(203,24){\line(1,0){54}}
\put(261,28){\vector(0,1){46}}
\put(261,74){\line(0,1){26}}
\put(261,100){\vector(-1,0){88}}
\put(173,100){\line(-1,0){65}}
\put(108,100){\vector(0,-1){49}}
\put(108,51){\line(0,-1){24}}
\thinlines
\put(129,62){\(\pi+iy\)}
\put(271,62){\(b+iy\)}
\put(184,114){\makebox(0,0){top edge tends to zero}}
\end{picture}
\caption{The contour for \eqref{eq:rays}. The rectangular path is
oriented counterclockwise. Take its lower side to the real interval
\([\pi,b]\) by a limit, using integrability at the square-root endpoint
\(b\). The upper side vanishes as \(H\to\infty\), leaving the two
vertical ray integrals with opposite signs.}
\label{fig:abel-contour}
\end{figure}

We need a lower bound for the negative real part of
\eqref{eq:rays}. On the ray from \(b\), \(|k_b(b+iy)|\le y^{-1/2}\).
Thus the absolute contribution is at most
\begin{equation}\label{eq:cost}
 \int_0^\infty\frac{C_1e^{-y}+(e-1-C_1)e^{-2y}}{\sqrt y}\dr y
 =\sqrt\pi\left(C_1+\frac{e-1-C_1}{\sqrt2}\right)<2.96 .
\end{equation}

On the ray from \(\pi\) the integrand in the negative real part is
\(\im V(\pi+iy)\,\re k_b(\pi+iy)\) by \eqref{eq:Vbounds}. Put
\(h=\pi+4\), \(D=b-\pi\), \(u=y/h\), \(w_0=y/D\) and
\(\alpha=\tfrac12\arctan w_0\). We have \(D\ge h/4\), so convexity
of the tangent gives \(u\ge w_0/4\ge\tan(\alpha/2)\). Hence
\[
 \begin{aligned}
 h\sqrt D\,\re\frac{1}{(h+iy)\sqrt{D-iy}}
 &=\frac{\cos\alpha+u\sin\alpha}
         {(1+u^2)(1+w_0^2)^{1/4}}\\
 &\ge\frac{1}{(1+u^2)(1+w_0^2)^{1/4}}
 \ge 1-u^2-w_0^2/4 .
 \end{aligned}
\]
For the last step, the two factors of the reciprocal product lie
in \([0,1]\) and their deficits from one are at most \(u^2\) and
\(w_0^2/4\). In particular the real part is positive, so
\eqref{eq:Vbounds} bounds the contribution from \(\pi\) below by
\begin{equation}\label{eq:gain}
 \frac{(b+4)C_1}{h\sqrt D}
 \left(1-\frac2{h^2}-\frac{1}{2D^2}\right)
 \ge\frac{2C_1}{\sqrt h}
 \left(1-\frac2{h^2}-\frac{1}{2(7.5-\pi)^2}\right)>1.07 .
\end{equation}
Here we used \(\int_0^\infty y^2e^{-y}\dr y=2\) and
\(b+4=D+h\ge2\sqrt{Dh}\).
Since \(\re V(t)=p(t)\), combining \eqref{eq:Jlower},
\eqref{eq:Avalues} and \eqref{eq:rays}--\eqref{eq:gain} gives
\[
 J(b)>0.14+1.76+1.07-2.96=0.01 .
\]
This completes the proof of Lemma~\ref{lem:abel}.

\subsection{Numerical inequalities}

For clarity, the rational enclosures used above can be obtained as
follows. Use \(3.14159<\pi<3.14160\) and \(2.71828<e<2.71829\),
from the seven- and eight-term alternating sums in
\(\pi=16\arctan(1/5)-4\arctan(1/239)\) and the exponential series
through \(1/12!\) with remainder less than \(2/13!\), respectively.
For \(0\le u<1\) use
\[
 0\le\atanh u-\sum_{j=0}^{19}\frac{u^{2j+1}}{2j+1}
 \le\frac{u^{41}}{41(1-u^2)},\qquad
 \log x=2\atanh\frac{x-1}{x+1}\quad(x\ge1).
\]
The remainder follows by summing a geometric majorant. In
\eqref{eq:A} these bounds give
\[
 \begin{aligned}
 A(2\pi)&>10.28(0.8813/2.5067-0.6225/3.2067)>1.6,\\
 A(7.5)&>11.5(1.0016/2.7387-0.7180/3.3911)>1.76 .
 \end{aligned}
\]
For the correction in \eqref{eq:Jlower} use the upper bound for
\(R\), lower bounds for \(\pi\) in the two parentheses and upper
bounds in both square roots. The two terms then exceed \(0.0704\)
and \(0.0785\), respectively. For the short range both estimates are
weakest at \(b=7.5\), where the gain exceeds \(2.08\) and the cost
is below \(3.01\). In \eqref{eq:cost} and \eqref{eq:gain} bound
\(C_1=(e+1/e)/2\) by substituting the indicated endpoints in each
term, giving an upper bound of \(2.955\) and a lower bound of
\(1.079\), respectively. In all these substitutions one may round the square roots
outwards to multiples of \(10^{-12}\) by squaring the endpoints.

\section*{Acknowledgment}
Mira guided the work. OpenAI's GPT-6 models in Codex developed the mathematical arguments,
the code and the Lean formalization. GPT-6.3 Astra drafted this paper.


\begin{thebibliography}{9}

\bibitem{HSZ}
J.~A. Hummel, S.~Scheinberg and L.~Zalcman,
\href{https://doi.org/10.1007/BF02813302}{A coefficient problem for
bounded nonvanishing functions}, \emph{J. Analyse Math.}
\textbf{31} (1977), 169--190.

\bibitem{Krzyz}
J.~Krzyż, \href{https://publications.mfo.de/bitstream/handle/mfo/2643/Report_01_06.pdf?isAllowed=y&sequence=1\#page=12}{A coefficient problem for bounded non-vanishing functions},
in \emph{Funktionentheorie}, Mathematisches Forschungsinstitut
Oberwolfach, Report 06/2001, p.~12. Restatement of the problem from
\emph{Ann. Polon. Math.} \textbf{20} (1967--68), p.~314.

\bibitem{MSUV}
M.~J. Martín, E.~T. Sawyer, I.~Uriarte-Tuero and D.~Vukotić,
\href{https://doi.org/10.1016/j.aim.2014.12.031}{The Krzyż conjecture
revisited}, \emph{Adv. Math.} \textbf{273} (2015), 716--745.
Page and equation references are to
\href{https://arxiv.org/pdf/1311.7668v3}{arXiv:1311.7668v3}.

\bibitem{Tanaka}
T.~Tanaka, A kernel-verified uniform bound of 0.85084 for the
Krzyż coefficient problem,
\href{https://hexagonmath.org/pdf/2612.00913v1}{Hexagon 2612.00913v1}
(2026).

\bibitem{Wikstrom}
F.~Wikström, A computer-assisted proof of Krzyż's conjecture for the
sixth coefficient,
\href{https://arxiv.org/pdf/2610.15206v2}{arXiv:2610.15206v2} (2026).

\bibitem{Xie}
X.~Xie, Krzyż's conjecture for the seventh coefficient,
\href{https://arxiv.org/pdf/2611.00397v1}{arXiv:2611.00397v1} (2026).

\end{thebibliography}
\end{document}